\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={How many private bits improve noisy gradient descent?},pdfauthor={Mark Gladden}}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\calC}{\mathcal C}
\newcommand{\calD}{\mathcal D}
\newcommand{\calR}{\mathcal R}
\newcommand{\calH}{\mathcal H}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\End}{\mathrm{end}}
\newcommand{\work}{\mathcal W}
\definecolor{ink}{HTML}{193F64}
\definecolor{sea}{HTML}{08766D}
\definecolor{copper}{HTML}{A84924}
\title{How many private bits improve\\noisy gradient descent?}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How many random bits are needed to improve the worst-case expected function gap at the last iterate of noisy gradient descent? We draw the list privately before optimization. The oracle sees the past and the current step, with no other information about future steps. Its noise has conditional mean zero and conditional second moment at most $\sigma^2$. For smooth convex objectives, $n$ updates and $0\le\sigma\le n^{-1/2}$ in normalized units, let $d$ be the optimal deterministic risk up to constants. We prove that $B\le n$ fair bits permit risk $o(d)$ exactly when $B/\max\{1,(\sigma/d)^2\}$ tends to infinity. The same criterion holds for caps on Shannon entropy and log support size. At $\sigma=1/n$, for $0\le b\le1$, a budget of $\lfloor n^b\rfloor$ bits permits risk $O(d\,n^{-\delta})$ for some fixed $\delta>0$ exactly when $b>0.35195663\ldots$. A common noisy quadratic and a restart argument give the converse even for signed steps. The construction uses nonnegative steps and controls noise and work jointly in a recursion with prescribed step sums. The optimal gain above threshold remains open.
\end{abstract}

\section{Private schedules and the onset of improvement}\label{sec:intro}

Suppose we have a menu of stepsize schedules. Each schedule can do badly on some objective. To rule out an improvement by a private draw from the menu, we need an objective that is hard \emph{in expectation} over that draw. The distinction matters even with exact gradients. Jeong and Hong \cite{JH} proved that no deterministic list can beat the Silver rate, whereas Divilkovskiy \cite[Theorem~2]{D} obtained a faster rate by drawing a list in advance. We ask how much randomness is needed when the gradient observations themselves are noisy.

At noise standard deviation $1/n$, even a menu of size $2^{O(n^{0.35})}$ cannot improve the deterministic order. With $\lfloor n^{0.36}\rfloor$ fair bits a polynomial improvement is possible. We determine the threshold between these behaviors. The quantitative gain we can prove is small. Even with $n$ bits our construction increases the guaranteed error exponent at this noise level from $1.1759783\ldots$ to $1.1774193\ldots$.

\subsection{Model}
Fix $n\ge2$ and $0\le\sigma\le n^{-1/2}$. A schedule is a list $h=(h_0,\ldots,h_{n-1})$ of finite real numbers. Its law $\mu$ can depend on $n$, $\sigma$ and the randomness budget. The entire list is drawn privately before the first update, independently of the instance. The algorithm runs
\begin{equation}\label{eq:gd}
 x_{i+1}=x_i-h_i(\nabla f(x_i)+\xi_i),\qquad 0\le i<n,
\end{equation}
and returns $x_n$. There are no value queries, momentum terms or output averages. We use the Euclidean norm. An instance consists of a finite-dimensional Euclidean space, a convex differentiable function $f$ on it with $1$-Lipschitz gradient, a minimizer $x_\star$, and a start with $\norm{x_0-x_\star}\le1$. Write $f_\star=f(x_\star)$.

The oracle may know the instance, horizon and schedule law. At call $i$ its information $\mathcal F_i$ consists of the executed steps, iterates and past answers, and may include $h_i$ itself. It receives no other signal of the schedule. Its response is a measurable kernel of this history using fresh innovations independent of the schedule draw, with
\begin{equation}\label{eq:oracle}
 \E[\xi_i\mid\mathcal F_i]=0,\qquad
 \E[\norm{\xi_i}^2\mid\mathcal F_i]\le\sigma^2.
\end{equation}
Thus the same response rule applies when a fixed list is replayed. The oracle may infer future steps from the prefix. Noise can depend on the past. We prove upper bounds allowing the current step to be visible and lower bounds even when it is hidden.

For a fixed law define
\[
 R(\mu)=\sup_{f,x_0,\mathrm{oracle}}\E_{\mu,\mathrm{oracle}}[f(x_n)-f_\star],
\]
where the supremum includes all admissible dimensions. In particular, the objective is fixed before the draw. We allow either nonnegative schedules or arbitrary signed schedules. Every construction uses nonnegative steps and every converse allows signed ones.

A budget of $B$ fair bits means a deterministic map from a uniform binary string of length $B$ to a list. We also consider separate caps on $\log_2|\operatorname{supp}\mu|$ for finite laws and on the Shannon entropy
\[
 H(\mu)=\sum_h \pi_h\log_2(1/\pi_h),\qquad \pi_h=\mu(\{h\}),
\]
for countable laws, summing over positive atoms. Entropy refers to \emph{whole lists}. We put $H=\infty$ if the law has a nondiscrete part. Constants in $\lesssim$ and $\asymp$ are absolute unless indicated. The logarithm $\log$ is natural.

\subsection{Results}
Define
\begin{equation}\label{eq:parameters}
 p=\log_2(1+\sqrt2),\qquad \rho=1/p,\qquad \nu=40/51,\qquad
 \gamma=\frac{\rho-\nu}{\rho(2-\nu)}=0.002223675\ldots .
\end{equation}
In particular $1/2<\nu<\rho<1$, with the strict comparison following from $(1+\sqrt2)^{40}<2^{51}$. For $a\in\{\rho,\nu\}$ and $N\ge1$ set
\begin{equation}\label{eq:scale}
 d_a(N)=\max\left\{N^{-1/a},\left(\frac{\sigma^{2-2a}}{N}\right)^{1/(2-a)}\right\},\qquad
 d=d_\rho(n),\qquad B_0=\max\{1,(\sigma/d)^2\}.
\end{equation}
Here $d$ is the deterministic risk scale and $1\le B_0\le n$. For any one of the three budgets above write $R_B$ for the infimum risk with budget at most $B$, keeping the sign convention fixed.

\begin{main}[Threshold]\label{thm:threshold}
Suppose $1\le B\le n$. For $n^{-p}\le\sigma\le n^{-1/2}$,
\begin{equation}\label{eq:threshold}
 d\min\{1,(B_0/B)^{1/2}\}\ \lesssim\ R_B\
 \lesssim\ d\min\{1,(B_0/B)^\gamma\}.
\end{equation}
For $0\le\sigma\le n^{-p}$,
\[
 d B^{p-2}\ \lesssim\ R_B\ \lesssim\ d B^{-\gamma}.
\]
For budgets $0\le B<1$ we have $R_B\asymp d$ throughout. Along any sequence with $n\to\infty$, $0\le\sigma\le n^{-1/2}$ and $0\le B\le n$,
\[
 \boxed{\quad R_B=o(d)\quad\Longleftrightarrow\quad B/B_0\longrightarrow\infty .\quad}
\]
\end{main}

The two powers in \eqref{eq:threshold} leave a wide interval for the gain at a specified budget. They agree on the onset even for arbitrarily slow divergence of $B/B_0$. The following bounds give Theorem~\ref{thm:threshold} and retain both contributions at small noise.

\begin{main}[Finite budgets]\label{thm:finite}
For every law $\mu$, with $L=\min\{n,1+H(\mu)\}$,
\begin{equation}\label{eq:lower}
 R(\mu)\ \gtrsim\ \max\{n^{-p}L^{p-2},\ \min\{d,\sigma/\sqrt L\}\}.
\end{equation}
For every integer $1\le B\le n$, put $U=(n/B)^p$ and $N=n/U^{\rho-\nu}=BU^\nu$. Some law generated by $B$ fair bits satisfies
\begin{equation}\label{eq:upper}
 R(\mu)\ \lesssim\ \min\{d,d_\nu(N)\}.
\end{equation}
A deterministic list attains $R\lesssim d$.
\end{main}

For $\sigma=0$ this gives $n^{-p}B^{p-2}\lesssim R_B\lesssim n^{-p}B^{p-1/\nu}$. Thus a polynomial-size menu rules out every fixed polynomial gain even in the absence of noise. At the other extreme $\sigma=n^{-1/2}$ we have $B_0=n$, and the noise lower bound rules out a vanishing relative error even without a randomness cap.

\paragraph{Power laws.}
For $\sigma=n^{-\alpha}$ with $1/2<\alpha<p$ we have
\begin{equation}\label{eq:power}
 d=n^{-e},\qquad e=\frac{1+2\alpha(1-\rho)}{2-\rho},\qquad
 B_0=n^\beta,\qquad \beta=2(e-\alpha)=\frac{p-\alpha}{p-1/2}.
\end{equation}
Call $R(\mu)=O(n^{-e-\delta})$ for a fixed $\delta>0$ a polynomial gain. By \eqref{eq:lower} it requires $H(\mu)=\Omega(n^{\beta+2\delta})$, hence at least this many bits of log support or fair randomness. For $B=\lfloor n^b\rfloor$ with $\beta<b\le1$, the construction achieves $\delta=\gamma(b-\beta)$ and the converse requires $\delta\le(b-\beta)/2$. Figure~\ref{fig:power} shows where some polynomial gain is possible. With $B=\lfloor n^\beta\log n\rfloor$ one can attain $o(d)$, while every fixed polynomial gain remains impossible.

For a specified gain the bounds may leave the question open. At $\sigma=1/n$ and $B=\lfloor\sqrt n\rfloor$ they guarantee a gain of $0.0003292\ldots$ in the exponent and allow up to $0.0740216\ldots$. They do not decide whether $\delta=0.001$ is attainable.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=5.9cm,y=3.35cm,font=\small,line join=round]
\def\by{.35195663352}
\def\bx{.64804336648}
\def\gy{.96069205208}
\begin{scope}
 \fill[sea!9] (0,1)--(1,1)--(1,0)--cycle;
 \draw[black!65] (0,1)--(0,0)--(1,0);
 \draw[black!55,densely dashed] (\bx,0)--(\bx,\by) (0,\by)--(\bx,\by);
 \draw[ink,very thick] (0,1)--(1,0);
 \fill[ink] (\bx,\by) circle[radius=1.65pt];
 \node[anchor=west,ink] at (0,1.13) {Bit exponent $b$};
 \node[below,yshift=-1pt] at (0,0) {$1/2$};
 \node[below] at (\bx,0) {$1$};
 \node[below] at (1,0) {$p$};
 \node[left,xshift=-3pt] at (0,0) {$0$};
 \node[left] at (0,1) {$1$};
 \node[left] at (0,\by) {\scriptsize $0.352$};
 \node[sea,align=center] at (.71,.765) {Polynomial\\gain possible};
 \node[align=center] at (.25,.18) {No polynomial\\gain};
 \node[below] at (.5,-.19) {Noise exponent $\alpha$};
\end{scope}
\begin{scope}[xshift=8.25cm]
 \draw[black!65] (0,1)--(0,0)--(1,0);
 \foreach \yp/\val in {0/0,.3333333/0.5,.6666667/1,1/1.5}{
  \node[left,xshift=-2pt] at (0,\yp) {$\val$};
  \draw[black!20] (0,\yp)--(1,\yp);}
 \draw[black!55,densely dashed] (1,0)--(1,\gy) (\by,0)--(\by,1);
 \node[anchor=west,ink] at (0,1.13) {Guaranteed gain $\times\,10^3$ at $\alpha=1$};
 \draw[sea,very thick] (0,0)--(\by,0)--(1,\gy);
 \fill[sea] (1,\gy) circle[radius=1.65pt];
 \node[below,yshift=-1pt] at (0,0) {$0$};
 \node[below] at (\by,0) {$\beta$};
 \node[below] at (1,0) {$1$};
 \node[anchor=west,align=left,sea,fill=white,inner sep=2pt] at (.026,.74) {$10^3\gamma(b-\beta)$\\for $b>\beta$};
 \node[below] at (.5,-.19) {Bit exponent $b$};
\end{scope}
\end{tikzpicture}
\caption{Budgets $B=\lfloor n^b\rfloor$ for noise $\sigma=n^{-\alpha}$. Left, a fixed polynomial gain is possible strictly above the boundary $\beta$ in \eqref{eq:power}. Right, the guaranteed gain in the exponent at $\alpha=1$, on a magnified vertical scale. At $b=1$ the guarantee is $0.001441\ldots$, whereas the converse allows up to $0.324021\ldots$. These curves are calculated bounds.}\label{fig:power}
\end{figure}

\subsection{Prior work and proof outline}
Altschuler and Parrilo \cite[Theorem~1.1]{silver} proved the convex Silver bound at lengths $2^k-1$, and Jeong and Hong \cite[Theorems~1.1 and~2.2]{JH} proved deterministic optimality and a count bound on large steps. With martingale-difference noise, D'Ambrosio \cite[Theorem~1.1]{DA} identified the exponent for signed deterministic lists up to subpolynomial factors. Bai and Zhou \cite[Theorems~2.2 and~3.12]{BZ} obtained constant-factor bounds for nonnegative deterministic lists. Their scale agrees with $d$ in our range. Taking $H=0$ in Theorem~\ref{thm:finite} gives the same constant-factor conclusion for signed lists.

Random learning rates occur, for example, in the stochastic approximation analysis of Mamalis, Stipanovi\'c and Voulgaris \cite[Theorem~1]{mamalis}, which assumes gradient dominance. Shen and Li \cite[Theorem~2 and Appendix~C]{SL} consider randomized batching and averaging on quadratics with prescribed rates. Their discussion after Proposition~C.3 identifies the need for a common adversary for random rates. Li \cite[Theorems~1.1 and~4.4]{order} studies a uniform random ordering subject to Silver window counts. In \cite[Theorem~3.2]{geometry} the entropy is that of step proportions \emph{within} a deterministic list. Heinrich's general comparison for restricted Monte Carlo \cite[Theorem~1]{Heinrich} permits an exponential increase in deterministic work and does not preserve the single trajectory \eqref{eq:gd}.

Our converse in Section~\ref{sec:lower} uses one noisy quadratic for the entire law. To exploit the count theorem of Jeong and Hong, we first obtain strict contraction for each atom separately by appending Silver blocks in the proof. This makes the cost of an atom of probability $\pi$ logarithmic in $1/\pi$. The same count allows a reduction in the degree of a quadratic residual before averaging over atoms.

The upper bound starts with the exact-gradient construction of Divilkovskiy \cite[Appendices~A, C and~E]{D}. The exponent $1/\nu$, the four anchor parameters, the branching probabilities and the cancellation of a signed correction are his. His Appendix~H.1 scales a function-value budget. Applying that enlargement to his randomized construction already suggests the noiseless bit bound. Indeed one can start at expected work of order $B$, multiply masses by $q^p$ for dyadic $q$ of order $n/B$, and use $q$ balanced copies at each leaf. This preserves the decisions and multiplies work by at most $q$. The resulting mass has order $q^p B^{1/\nu}$. Our proof for noisy gradients must also control the errors of comparisons that span many updates.

Section~\ref{sec:compare} proves the stochastic comparison and Section~\ref{sec:split} gives the branch identities with every discarded term retained. In Section~\ref{sec:cost} a common inequality controls work and noise. We adapt the decreasing chain of Bai and Zhou to preserve the exact mass of every block, including those with random lengths. Section~\ref{sec:join} joins the blocks into a last-iterate guarantee and enforces both budgets in one restriction of the law. Section~\ref{sec:entropy} gives consequences for concentration and R\'enyi entropy.

\section{What the entropy of the list forces}\label{sec:lower}

For this section let $0<\varepsilon$ satisfy $R(\mu)\le\varepsilon$, and put $h^+=\max\{h,0\}$. All lower bounds apply to every such $\varepsilon$, hence to the risk by taking a limit. We may suppose the risk finite.

\subsection{A count for each atom}
The count theorem we need concerns strict contraction of squared distance. A small expected function gap by itself gives no such contraction for a rare atom.

\begin{lemma}\label{lem:count}
At every atom $h$ of probability $\pi>0$, for all $\kappa>1$,
\begin{equation}\label{eq:count}
 \sum_{i=0}^{n-1}\min\{h_i^+,\kappa\}
 \lesssim n\kappa^{1-\rho}+
 \kappa\bigl(1+\log_+(2\kappa\varepsilon/\pi)\bigr),
 \qquad \log_+ t=\max\{0,\log t\}.
\end{equation}
\end{lemma}
\begin{proof}
With exact gradients the gap of this list is at most $\varepsilon/\pi$ on every admissible instance, since all other gaps are nonnegative. On a $1$-smooth, $1/\kappa$-strongly convex objective, take an arbitrary starting distance $r>0$. Rescale to $f(r\,\cdot)/r^2$ and start at $x_0/r$. The steps are unchanged, so
\[
 \norm{x_n-x_\star}^2/r^2\le 2\kappa\varepsilon/\pi.
\]
Append copies of a deterministic Silver block with length $m=2^k-1$, taking the first such length with $m^p\ge2\kappa$. Theorem~1.1 and (1.4)--(1.5) of Altschuler and Parrilo \cite{silver} bound the final gap of one such block by its initial squared distance divided by $2m^p$. Thus each block at least halves squared distance and costs $O(\kappa^\rho)$ steps. With $O(1+\log_+(2\kappa\varepsilon/\pi))$ copies the enlarged list has squared-distance ratio at most $1/2$, uniformly over all dimensions, objectives in this subclass and starts distinct from the minimizer.

For precisely this strict supremum bound, Jeong and Hong \cite[Theorem~2.2, (2.2)--(2.3)]{JH} show that a real list of length $m'$ has at most $C m' s^{-\rho}$ steps at least $s$, for every $0<s\le\kappa$. The original count is no larger. Integrating in $s$ proves \eqref{eq:count}. The appended blocks are used only for this proof.
\end{proof}

\subsection{One quadratic for all lists}
Take $\sigma>0$, $\varepsilon\le1/32$, and use $f(x)=\lambda x^2/2$ with $\lambda=32\varepsilon$, $x_0=1$, and independent symmetric signs times $\sigma$ as noise. For a fixed list the expected gap is
\begin{equation}\label{eq:quadratic}
 \frac{\lambda}{2}\left[
 \prod_j(1-\lambda h_j)^2+
 \sigma^2\sum_i h_i^2\prod_{j>i}(1-\lambda h_j)^2
 \right].
\end{equation}
This follows by expanding \eqref{eq:gd} and using orthogonality of the innovations, as in the scalar transfer formula in \cite[Section~3.1]{SL}. We use the small-step cutoff idea of Bai and Zhou \cite[(2.7)--(2.10)]{BZ} on an event selected by this one instance.

Put $S=1/(2\lambda)$ and
\[
 I(h)=\left\{i:\ \sum_{j>i}h_j^+\le S\right\},\qquad V(h)=\sum_{i\in I(h)}(h_i^+)^2 .
\]
For every $i\in I(h)$ the strict suffix product is at least $1/2$. Negative steps contribute factors at least one and the product of the other factors is at least one minus the sum of their decrements. The same holds for the full product if $\sum h_j^+\le S$. Averaging \eqref{eq:quadratic} gives
\[
 \PP\left\{\sum_j h_j^+\le S\right\}\le \frac{8\varepsilon}{\lambda}=\frac14,\qquad
 \E V\le \frac1{4\sigma^2}.
\]
With probability at least $1/2$, the positive mass exceeds $S$ and $V\le1/\sigma^2$. On this event the tested indices include the crossing step, so their positive mass is at least $S$. By Cauchy--Schwarz, $S^2\le n/\sigma^2$ and
\begin{equation}\label{eq:floor}
 \varepsilon\ge\frac{\sigma}{64\sqrt n},\qquad
 J=\frac{2}{S\sigma^2}=\frac{128\varepsilon}{\sigma^2}\ge\frac{2}{\sigma\sqrt n}\ge2.
\end{equation}
Steps above $J$ in the tested suffix carry at most $V/J\le S/2$. Hence $\sum_i\min\{h_i^+,J\}\ge S/2$ there.

If $\varepsilon\le\sigma/16$ then $2J\varepsilon\le1$. Apply Lemma~\ref{lem:count} at $\kappa=J$ and divide by $S$ to obtain, at every atom in this event,
\begin{equation}\label{eq:atom}
 1\lesssim n\varepsilon^{2-\rho}\sigma^{-2+2\rho}
      +(\varepsilon/\sigma)^2\bigl(1+\log(1/\pi)\bigr).
\end{equation}
When $1+H<n$, integrate over the event, using its mass and bounding the entropy contribution by the total entropy. It follows that
\[
 \varepsilon\gtrsim
 \min\left\{\left(\sigma^{2-2\rho}/n\right)^{1/(2-\rho)},\
 \sigma/\sqrt{1+H}\right\}.
\]
The first entry equals $d$ when $\sigma\ge n^{-p}$ and is at least $\sigma$ otherwise. For $1+H\ge n$ use \eqref{eq:floor} directly. The cases $\varepsilon>1/32$ or $\varepsilon>\sigma/16$ are immediate up to constants. This proves the noise term of \eqref{eq:lower}.

A pointwise consequence is useful. In the transition range $n^{-p}\le\sigma\le n^{-1/2}$, if $\varepsilon\le c d$ for a small enough absolute $c$, the first term of \eqref{eq:atom} can be absorbed. On a set of mass at least half, each atom has probability at most $\exp(-c'\sigma^2/\varepsilon^2)$. This assertion leaves room for a heavier atom outside that set.

\subsection{Reducing the degree before averaging}
We now prove the other term of \eqref{eq:lower}, using exact gradients even when $\sigma>0$. We can assume $\varepsilon\le n^{-p}$. A list has residual polynomial
\[
 P_h(\lambda)=\prod_{i=0}^{n-1}(1-\lambda h_i),\qquad
 \lambda\E_\mu P_h(\lambda)^2\le 2\varepsilon\quad (0\le\lambda\le1).
\]
Splitting a quadratic residual at a threshold also occurs in Tsai et al.\ \cite[Lemma~2.2]{Tsai}, who use it to count large positive steps. Here the count permits replacement of many small factors on a common interval.

Suppose first that $L=1+H<n$. Retain the atoms with $\log_2(1/\pi)\le 2L$, of total probability at least $1/2$ by Markov's inequality. For $\kappa=2(n/L)^p$ we have $\kappa\varepsilon\le2$ and $n\kappa^{-\rho}\le L$, so \eqref{eq:count} bounds the truncated sum by $C\kappa L$ on every retained atom. At most $CL$ factors have $h_i>\kappa$. Put
\[
 Q_h(\lambda)=(1-\lambda\kappa)^{\lceil CL\rceil}
                 \prod_{i:\,h_i>\kappa}(1-\lambda h_i).
\]
Then $\deg Q_h=O(L)$, $Q_h(0)=1$, and $|Q_h(\lambda)|\le|P_h(\lambda)|$ for $0\le\lambda\le1/(2\kappa)$. Indeed on this interval
\[
 \log(1-\lambda h)\ge (h/\kappa)\log(1-\lambda\kappa)
 \quad(0\le h\le\kappa)
\]
by concavity, while negative steps only increase the absolute product.

The conditional average $\bar Q$ on the retained set satisfies $\lambda\bar Q(\lambda)^2\le4\varepsilon$ on the common interval by Jensen's inequality. Writing $Q(\lambda)=1+\lambda s(\lambda)$ in the weighted polynomial inequality of Arjevani and Shamir \cite[Appendix~B, Lemma~3]{AS} gives
\begin{equation}\label{eq:poly}
 \max_{0\le\lambda\le A}\lambda Q(\lambda)^2\ge\frac{A}{(2m+1)^2}
 \quad\text{if }\deg Q\le m,\quad Q(0)=1.
\end{equation}
Indeed the odd polynomial $y Q(Ay^2)$ has derivative $1$ at zero. Its supremum norm on $[-1,1]$ is at least $1/(2m+1)$ by Bernstein's inequality. Equivalently, compare it with the Chebyshev polynomial of degree $2m+1$ scaled to derivative $1$ at zero. A strictly smaller norm would force a zero of the difference between every two successive extrema, with the central zero of multiplicity at least three.

Taking $A=1/(2\kappa)$ gives $\varepsilon\gtrsim1/(\kappa L^2)\asymp n^{-p}L^{p-2}$. When $L=n$ simply take the average of $P_h$ itself, using $A=1$ and $m=n$ in \eqref{eq:poly}. The average exists coefficientwise even for nondiscrete draws, by interpolation at $n+1$ distinct positive curvatures in $(0,1]$ where the second moments are finite. This completes the converse.

\section{A stochastic comparison across a block}\label{sec:compare}

For the remainder of the construction all steps are nonnegative. We give the block estimate that will be used to generate a list. A block from observation $k$ to observation $j$ contains $j-k$ actual updates. We count both endpoints among its $j-k+1$ observations, even if we never call the oracle at the last endpoint. Use the notation of Divilkovskiy \cite[Appendix~A.2]{D},
\[
 f_i=f(x_i),\quad g_i=\nabla f(x_i),\quad G_i=\norm{g_i}^2,\quad
 y_i=x_i-g_i,\quad \phi_i=f_i-G_i/2,\quad t_i=1+\sum_{\ell<i}h_\ell.
\]
These are true values and gradients used only for the proof. The mass and signed quantity of the block are
\begin{equation}\label{eq:mass}
 M=t_j-t_k+1,\qquad
 \calC_{k:j}=\sum_{\ell=k}^{j-1} h_\ell[2(f_\ell-f_j)+(1-h_\ell)G_\ell]
                       -M(M-1)G_j.
\end{equation}
In particular the mass is one plus the sum of actual steps. We abbreviate $\calC_{k:j}$ to $\calC$ when the endpoints are clear.

\begin{proposition}[Blocks of prescribed mass]\label{prop:block}
For all $M,U\ge1$ there is a finite random construction of a block of mass exactly $M$, independent of the input and of the oracle innovations. Put $\work(M)=M^\nu\min\{M,U\}^{\rho-\nu}$. Then
\begin{equation}\label{eq:block}
 \E[\text{observations}]\lesssim\work(M),\qquad
 \E[\text{binary decisions}]\lesssim (M/U)^\nu,\qquad
 \E\calC\ge -C\sigma^2 M^2.
\end{equation}
There are no decisions for $M\le U$. The last bound holds for any convex $1$-smooth objective, any square-integrable start before the fresh draw and any oracle as in \eqref{eq:oracle}, with arbitrary prior history. Binary decisions here may be biased.
\end{proposition}

Sections~\ref{sec:compare}--\ref{sec:cost} prove the proposition. The extension to objectives without a minimizer is needed in Section~\ref{sec:join}. For any fixed finite list, $\norm{\nabla f(x)}\le\norm{\nabla f(0)}+\norm{x}$ implies square integrability at each successive iterate, and at most quadratic growth of $|f|$ gives integrability of the values. All the random trees constructed below have finitely many possible realizations for fixed parameters.

\subsection{Two support pairs}
In the proof of the comparisons, condition on the entire schedule tree $\mathcal T$. This is conditioning by the analyst. At each call the oracle still receives only the history in $\mathcal F_i$. Given that history, the fresh innovation is independent of $\mathcal T$, so \eqref{eq:oracle} holds also given $\mathcal F_i\vee\sigma(\mathcal T)$. Write $\E_i$ for this conditional expectation and $\E$ for expectation over the trajectory at fixed tree. Section~\ref{sec:split} uses a different conditioning for the branch corrections.

Smooth convex interpolation gives, for every $x,z$ with $g(x)=\nabla f(x)$, $y(x)=x-g(x)$ and $\phi(x)=f(x)-\norm{g(x)}^2/2$,
\begin{equation}\label{eq:support}
 \phi(z)\ge\phi(x)+\ip{g(x)}{y(z)-y(x)} .
\end{equation}
Apply a unit descent step at $z$ to $f-\ip{g(x)}{\cdot}$, which is minimized at $x$. Suppose $(v,w)$ is known before a block, $v$ is square-integrable, $w$ is integrable, and $w\ge\phi_\ell+\ip{g_\ell}{v-y_\ell}$ throughout the block, including its endpoint. Then
\begin{equation}\label{eq:tel}
 \E\calC\le
 \E\!\left[\norm{x_k-v}^2-\norm{y_j-v}^2-2M(\phi_j-w)-M^2G_j\right]
 +\sigma^2\sum_{\ell=k}^{j-1}h_\ell^2.
\end{equation}
Indeed $2\ip{g_\ell}{x_\ell-v}\ge 2(f_\ell-w)+G_\ell$. Expand each squared distance using \eqref{eq:oracle}, telescope the actual steps, and include a final virtual noiseless unit step from $x_j$ to $y_j$. Its contribution is at least $2(f_j-w)$. Rearrangement gives \eqref{eq:tel}, the noisy version of \cite[(A.1)]{D}.

For $i<j$ and $h_i\ge1$, set $u=h_i-1$ and $B'=t_j-t_i-u$, the mass of the intervening block $i+1$ through $j$. Define the endpoint comparison
\begin{equation}\label{eq:R}
 \calR_{ij}=(B'-u)(\phi_i-\phi_j)+u^2G_i-(B')^2G_j-\calC_{i+1:j}.
\end{equation}
The symbol $B'$ is local to this comparison.

\begin{lemma}\label{lem:comparison}
For a fixed tree, a comparison across any such span satisfies
\begin{equation}\label{eq:comparison}
 \E\calR_{ij}\ \ge\ -\sigma^2\sum_{\ell=i}^{j-1}h_\ell^2 .
\end{equation}
\end{lemma}
\begin{proof}
We adapt \cite[Lemma~A.1]{D} using the conditional interpolation argument of Bai and Zhou \cite[proof of Theorem~3.4, after (3.20)]{BZ}, related to Hu and Ouyang \cite[Lemma~3.4]{HO}. Put $Y=y_j$, $d'=y_i-Y$, $A=y_i-u g_i$ and $m=\E_iY$. Use \eqref{eq:tel} on $i+1$ through $j$ first with $(y_i,\phi_i)$ and then with $(m,\E_i\phi_j)$. The second pair satisfies the support inequalities simultaneously at all points. In \eqref{eq:support} set $z=x_j$ and condition at $i$ for each fixed $x$ in a countable dense set, then use continuity in $x$. This justifies substitution of later random observations.

We have $x_{i+1}=A-h_i\xi_i$. In both bounds for $\E\calC_{i+1:j}$ set aside the terms $-(B')^2\E G_j+\sigma^2\sum_{\ell=i}^{j-1}h_\ell^2$, charging the noise at $i$ by conditional centering. The first remaining bound is
\[
 \E\bigl[u^2G_i-\norm{d'}^2+2B'(\phi_i-\phi_j)\bigr].
\]
In the second, the value term has mean zero. The distance difference is
\[
 \E\norm{A-m}^2-\E\norm{Y-m}^2
   =\E\norm{A-Y}^2-2\E\norm{Y-m}^2\le\E\norm{d'-u g_i}^2 .
\]
Averaging leaves at most $\E[u^2G_i+B'(\phi_i-\phi_j)-u\ip{g_i}{d'}]$ besides the common terms. Now $\ip{g_i}{d'}\ge\phi_i-\phi_j$ by \eqref{eq:support}, and $u\ge0$.
\end{proof}

The noise charge can be attained. On $f(x)=x^2/2$ with $h_i=2$ and $j=i+1$, \eqref{eq:R} gives $-4x_i\xi_i-4\xi_i^2$. Its expectation is $-4\sigma^2$ for saturated variance. A pointwise lower bound of that size fails.

\subsection{Short leaves}
We use D'Ambrosio's exact-mass leaf \cite[(7) and Lemma~2.1]{DA}. We include the proof to check the enlarged objective class. Take $\lfloor M-1\rfloor$ unit steps followed by the fractional remainder, omitting a zero remainder. There are at most $M$ steps and
\begin{equation}\label{eq:leaf}
 \E\calC\ge-4M^3\sigma^2 .
\end{equation}
For $M=1$ the block has one observation and $\calC=0$. For a step $0<h_i\le1$ put $\Delta_i=g_i-g_{i+1}$. Summing \eqref{eq:support} in the two directions gives $h_i\ip{\Delta_i}{g_i+\xi_i}\ge\norm{\Delta_i}^2$. Hence
\[
 G_{i+1}\le G_i-(2/h_i-1)\norm{\Delta_i}^2+2\ip{\Delta_i}{\xi_i}
          \le G_i+\norm{\xi_i}^2.
\]
The one-sided inequality gives
\[
 2(f_i-f_{i+1})\ge h_i(G_i+G_{i+1})+(1-h_i)\norm{\Delta_i}^2
                   +2h_i\ip{g_{i+1}}{\xi_i}.
\]
In the last inner product subtract $\nabla f(x_i-h_i g_i)$ in expectation to get a lower bound $-h_i\sigma^2$ for the expected inner product. Telescope the value differences up to $j$ and use $\E G_\ell\ge\E G_j-M\sigma^2$ for every observation. The total coefficient of $\E G_j$ in the sum in \eqref{eq:mass} is
\[
 \sum_{i=k}^{j-1} h_i\left(2\sum_{\ell=i}^{j-1}h_\ell+1-h_i\right)=M(M-1).
\]
The loss is at most $\sigma^2[M^2(M-1)+2(M-1)^2]$, proving \eqref{eq:leaf}.

\section{Private branching and the cost of comparisons}\label{sec:split}

We now specify the local recursion. We follow \cite[Appendices~C.1--C.3 and~E]{D}, writing the splits as exact identities so that every comparison used in the noiseless inequalities can be charged by Lemma~\ref{lem:comparison}. The rules for choosing a split or stopping are given in Section~\ref{sec:cost}.

\subsection{Endpoint coordinates and the ordinary split}
Define $P_{-1}=0$ and
\[
 P_i(u,v)=2 f_i+\sum_{\ell<i}h_\ell[2f_\ell+(1-h_\ell)G_\ell]
          +(u+v-2t_i)\phi_i-(u-t_i)(v-t_i)G_i .
\]
Direct substitution gives
\begin{equation}\label{eq:P}
 \calC_{k:j}=(P_j-P_{k-1})(t_j-M,t_j-M),\qquad
 \calR_{ij}=(P_i-P_j)(t_i,t_j).
\end{equation}
For the first identity $t_j-M=t_k-1$, where $P_{k-1}$ includes exactly the preceding step contribution if $k>0$. The second follows by collecting the terms for the intervening block in \eqref{eq:R}. Both identities are algebraic in the records, so the true gradients need not be the vectors used in the updates.

An ordinary block carries $\calD_{\ord}=\calC$. An anchored block of parameter $a\in(0,1)$ has a specified earlier observation $o<k$ with $h_o\ge1$ and
\[
 (t_j-t_o)/M=x_a=2/(1+a),\qquad \calD_a=\calC+(1-a^2)\calR_{oj}.
\]
Discarding its anchor means retaining the extra comparison as a separate term and using an ordinary block. Its span has total step length $x_a M\le2M$.

Use backward coordinates $\widehat P_i(u,v)=P_i(t_j-Mu,t_j-Mv)$. A child from $r$ down to $\ell$ has mass $(r-\ell)M$ and endpoint time $t_j-M\ell$. A gap from $\ell$ to $r'\le\ell$ between children gives the connector step $1+M(\ell-r')$ at the earlier endpoint. The first child starts at $1$, the last ends at $0$. The connector replaces the virtual unit in the earlier child's mass, and the observation counts add.

Write $Q$ for a child's endpoint polynomial $\widehat P$ minus its predecessor's, using $\widehat P_{k-1}$ for the first child. Thus $Q(r,r)=\calC_{\rm child}$ and the sum of $Q(1,1)$ gives the parent's $\calC$. Every $Q$ is linear in the three coordinates
\[
 \mathbf v(u,v)=(1,(u+v)/2,uv).
\]
Write $Q[\eta]$ for the linear form applied to a vector $\eta$, so $Q[\mathbf v(u,v)]=Q(u,v)$.

For $0<x<1$ set $\ell=(1-x)/(1+x)$. An ordinary split uses relative masses $\ell,x$ and connector $s=1+\ell xM$. Its right child has the left child's endpoint $i_{\rm L}$ as anchor of parameter $x$, since $(1-\ell)/x=2/(1+x)$. Then
\begin{equation}\label{eq:ordinary}
 \calC=\calC_{\rm left}+x^{-2}\calD_{x,\rm right}
       =\calC_{\rm left}+x^{-2}\calC_{\rm right}
          +(x^{-2}-1)\calR_{i_{\rm L}j}.
\end{equation}
Indeed for the right child's difference $Q$, $\calR_{i_{\rm L}j}=-Q(1-\ell,0)$ and
$\mathbf v(1,1)+(x^{-2}-1)\mathbf v(1-\ell,0)=x^{-2}\mathbf v(x,x)$.
We use $x=5/12$ when entering the randomized recursion. The deterministic Silver split uses $x=\sqrt2-1=\ell$ and discards the right anchor.

\subsection{Two continuations of an anchored block}
For $a=5/12$ or $3/8$ take $V=11/5$. For $a=25/167$ or $15/113$ take $V=7/3$. Denote the two pairs of types by large and small, respectively. Put
\[
 k'=(V+1)/2,\quad b=1/k',\quad J=2k'-a,\quad
 q=\frac{1-a}{k'-a},\quad \bar q=1-q,\quad
 \Lambda=V^2-1,\quad \theta=1-a^2.
\]
For this split set $W=k'+a(k'-1)$, $c=3/8$, and for $0\le i\le4$ put
\[
 d_i=(5/11)^{4-i},\qquad
 z_i=\frac{1-d_i^2}{k'+\sqrt{(k')^2-W(1-d_i^2)}} .
\]
The quadratic $\Phi(t)=1-2k't+Wt^2$ takes the values $d_i^2$ here, with $z_0>\cdots>z_4=0$ and $1/J<z_0<1/V<b$. The numerical inequalities are checked below.

Run two common ordinary children, first from $1$ to $b$, then from $1/V$ to $z_0$, with endpoints $i_1,i_2$. Write $\calC_{\rm com}=\calC_1+V^2\calC_2$ and set
\begin{equation}\label{eq:H}
 \calH=\theta(\widehat P_o-\widehat P_{i_2})(x_a,0)
       +\frac{q}{\bar q}\Lambda(\widehat P_{i_2}-\widehat P_{i_1})(b,0).
\end{equation}
Choose A with probability $q$ and B with probability $\bar q$, independently of previous draws and oracle innovations. This choice never uses the value of $\calH$.

\paragraph{Continuation A.}
Use four children, the $i$th running from $r_i$ to $z_i$, anchored at the immediately preceding endpoint with parameter $c$, where
\[
 r_i=z_i+\tfrac{1+c}{2}(z_{i-1}-z_i),\qquad
 \mu_i=\frac{(d_{i-1}+d_i)^2}{(z_{i-1}-z_i)^2}.
\]
Let $\calR_i$ be its comparison. The exact expansion is
\begin{equation}\label{eq:A}
 \calD_a=\calC_{\rm com}-\frac{\bar q}{q}\calH
        +\sum_{i=1}^4\mu_i\calD_{c,A_i}
        +\frac{\theta}{q}\calR_{oj}
        +\sum_{i=1}^4(\mu_i c^2-W)\calR_i .
\end{equation}

\paragraph{Continuation B.}
Use one child from $1/J$ to $0$ anchored at $i_1$, across the second common child. Its parameter is $a/J$ since $Jb=2/(1+a/J)$. Here
\begin{equation}\label{eq:B}
 \calD_a=\calC_{\rm com}+\calH+J^2\calD_{a/J,B}.
\end{equation}
A large input type gives $25/167$ or $15/113$ on B. For a small input type use an ordinary B child, retaining $(J^2-a^2)\calR_{i_1j}$ separately.

\begin{proof}[Verification of \eqref{eq:A}--\eqref{eq:B}]
We give the calculation from \cite[Lemma~C.1]{D} with the remainders. Write $Q_2=\widehat P_{i_2}-\widehat P_{i_1}$. The first two contributions to $\calC$ total $\calC_{\rm com}-\Lambda Q_2(b,0)$, since
$\mathbf v(1,1)+\Lambda\mathbf v(b,0)=(V^2,V,1)$.
On B subtract $(\Lambda/\bar q)\calR_{i_1j}$ from $\calD_a$. The common part becomes $\calC_{\rm com}+\calH$, and the last difference has coefficient vector
\[
 \mathbf v(1,1)-\theta\mathbf v(x_a,0)+(\Lambda/\bar q)\mathbf v(b,0)
    =(J^2,J,1)=J^2\mathbf v(1/J,1/J).
\]
Restore the comparison using $\Lambda/\bar q=J^2-a^2$.

On A subtract $(\theta/q)\calR_{oj}$. Now the common part is $\calC_{\rm com}-(\bar q/q)\calH$ and every remaining difference has vector
$\mathbf v(1,1)+(\theta\bar q/q)\mathbf v(x_a,0)=(W,k',1)$.
For $u=z_{i-1}$ and $v=z_i$,
\[
 (W,k',1)+(\mu_i-W)\mathbf v(u,v)=\mu_i\mathbf v(r_i,r_i).
\]
Indeed the first coordinates agree, and evaluation against $(t^2,-2t,1)$ for $t=u,v$ reduces to $\Phi(t)=\mu_i(t-r_i)^2$. These equalities follow from $d_{i-1}/d_i=(1-c)/(1+c)$. Since $-Q(u,v)=\calR_i$, the resulting coefficient $\mu_i-W$ splits into $\mu_i(1-c^2)$ and $\mu_i c^2-W$. The latter is nonnegative by the mean value theorem applied to $\sqrt\Phi$ between $v$ and $u$, since
\[
 ((\sqrt\Phi)')^2=W+\frac{(k')^2-W}{\Phi},\qquad
 (k')^2-W=(k'-1)(k'-a)>0,\qquad
 d_i-d_{i-1}=c(d_i+d_{i-1}).
\]
Restoring the parent comparison proves the formula.
\end{proof}

\subsection{Two different conditionings}\label{sec:orders}
Expand an entire finite tree, multiplying each child expression by its coefficient in the parent identity. For \emph{residual comparisons}, fix the whole tree and apply Lemma~\ref{lem:comparison}. Each residual with coefficient $r\ge0$ costs at most $r\sigma^2$ times the sum of squared steps across its span, before multiplication by ancestor coefficients. At a regular split all such coefficients are bounded by absolute constants and each span has total step length at most $2M$, including any discarded incoming anchor.

For the signed terms containing $\calH$, return to the original, unrestricted tree law. Reveal decisions in execution order, together with the innovations used at completed calls. The common children have the same rules in A and B. Just before the A/B choice we know the node, its incoming coefficient and its planned end time $t_j=t_k+M-1$, even though the end index $j$ can still vary. The common prefix fixes $x_{i_2}$, hence its true gradient and value. The polynomial at $i_2$ uses neither its outgoing step nor the answer to that call.

Thus $\calH$ and its incoming coefficient are known before revealing the fresh choice. The conditional mean multiplier is $q(-\bar q/q)+\bar q=0$. The oracle can see the outgoing step when it answers at $i_2$, after all the data in $\calH$ are fixed. Summing over the finitely many possible nodes proves cancellation. Revealing the total length or conditioning on a length cap at this stage could change the branch probabilities.

For an ordinary root let $Z$ sum two kinds of charges, each multiplied by its ancestor coefficients.
\begin{itemize}
\item Charge each residual comparison its local coefficient times the sum of squared steps it spans.
\item Charge each short leaf $4M^3$ using its own mass, with zero allowed for a mass-one leaf.
\end{itemize}
An incoming anchor is charged at the node that discards it, unless already separated as a residual at its parent. The two expectation arguments and \eqref{eq:leaf} give
\begin{equation}\label{eq:Z}
 \E\calC_{\rm root}\ge-\sigma^2\E Z .
\end{equation}
This argument uses no sign assumption on individual noisy realizations.

\section{Controlling work and noise without logarithmic losses}\label{sec:cost}

For each subtree use $Z$ for its own cost with incoming coefficient one. It can include a comparison starting before the subtree. Add the internal energy $E_0=\sum h_i^2$ of its actual steps and normalize by its mass,
\begin{equation}\label{eq:energy}
 Q_*=(Z+E_0)/M^2 .
\end{equation}
These quantities depend on the tree alone. In a split let $s_i$ be child $i$'s relative mass, $k_i$ its coefficient, $q_i$ its probability of occurrence, and $w_i=k_i s_i^2$. The regular rows are the ordinary split at $5/12$, the deterministic Silver split, and the four anchored splits. Their coefficients in child order are $1,x^{-2}$ for a two-child split and $1,V^2,\mu_1,\ldots,\mu_4,J^2$ for the anchored possibilities. Common children have probability one. For any realized regular split,
\begin{equation}\label{eq:coarse}
 Q_{*,{\rm parent}}\le C+\sum_{\rm realized} w_i Q_{*,i}.
\end{equation}
Indeed $E_0\le(M-1)^2$ and the finitely many residuals have total cost $O(M^2)$ by Section~\ref{sec:orders}.

A sharper identity holds for the ordinary two-child split of \eqref{eq:ordinary} with connector $s=1+\ell xM$ when we discard the right anchor immediately. For arbitrary ordinary subtrees,
\begin{equation}\label{eq:energyexact}
 Q_{*,{\rm parent}}=\ell^2 Q_{*,{\rm left}}+Q_{*,{\rm right}}
                          +\bigl(s/(xM)\bigr)^2 .
\end{equation}
The cost of the comparison is $(x^{-2}-1)(s^2+E_{0,{\rm right}})$. Adding the parent's internal energy makes the coefficients of both right energy and connector square exactly $x^{-2}$. This recovers the deterministic recursion of Bai and Zhou \cite[(3.3)]{BZ} for tree costs, including when the subtrees themselves use random decisions.

\subsection{Regular rows}
A constant normalized noise allowance fails even for Silver, where $\sum q_iw_i=1+(\sqrt2-1)^2$. Instead carry a positive state $v$, initially one, which scales the noise allowance. In this section $a_0$ denotes a work exponent. Use $a_0=\rho$ for Silver and $a_0=\nu$ for the other rows. Put $c_i=s_i^{a_0}$ and assign the fees of \cite[Appendix~C.3]{D},
\[
 F_{\ord}=1,\qquad F_{\rm large}=0.99625,\qquad F_{\rm small}=0.99647 .
\]
The Silver row uses ordinary fees. When a B child loses its anchor at the split, use the ordinary fee for it.

\begin{lemma}\label{lem:rows}
In every regular row, $1/500<s_i<1/2$ and
\begin{equation}\label{eq:rows}
 \frac{\sum_iq_i c_i F_i}{F_{\rm parent}}\le1,\qquad
 \sum_i q_i(c_i^2w_i)^{1/3}<0.99,\qquad
 1/4<(c_i/w_i)^{2/3}<10 .
\end{equation}
\end{lemma}
\begin{proof}
The first inequality uses \cite[(C.5)--(C.6)]{D} and $c_i=1/2$ for Silver. The table gives rational upper bounds for the first two quantities.
\begin{center}
\begin{tabular}{lrr}
\toprule
Parent rule & Work ratio & Mixed sum\\
\midrule
Ordinary, $x=5/12$ & $0.999990$ & $0.981$\\
Silver & $1$ & $0.981$\\
$a=5/12$ & $0.999991$ & $0.957$\\
$a=3/8$ & $0.999830$ & $0.957$\\
$a=25/167$ & $0.999968$ & $0.963$\\
$a=15/113$ & $0.999975$ & $0.963$\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility we specify the interval arithmetic. For a two-child split use $w_i=\ell^2,1$. In an anchored row the two common weights are $(1-b)^2,V^2(1/V-z_0)^2$, the A weights are $[(1+c)(d_{i-1}+d_i)/2]^2$, and the B weight is $1$. Enclose each square root of $r$ by the successive multiples of $10^{-12}$ starting with $10^{-12}\lfloor\sqrt{\lfloor 10^{24}r\rfloor}\rfloor$. Bound each knot by division in reverse denominator order, and each difference by subtracting opposite endpoints. This gives $1/J<z_0<1/V$ and the mass bounds in the statement. For Silver one can simply use $0.414213<\sqrt2-1<0.414214$. For every other row enclose $c_i$ between grid points by comparing their $51$st powers to the $40$th powers of the mass endpoints. Sum the upper work terms and round each $(c_i^2w_i)^{1/3}$ up to the same grid before summing with the $q_i$. For the last test compare the lower and upper ratios $c_i^2/w_i^2$ with $1/64$ and $1000$ by cross multiplication. All checks thus use integer operations.
\end{proof}

Pass state $v_i=v(c_i/w_i)^{2/3}$ to each child. This choice equates the two normalized sums for the state-dependent part of work and for noise, since
\[
 c_i(v_i/v)^{-1/2}=w_i(v_i/v)=(c_i^2w_i)^{1/3}.
\]
Equivalently it balances the two factors in H\"older's inequality for this mixed sum. Lemma~\ref{lem:rows} gives
\begin{equation}\label{eq:regular}
 \sum_i q_iw_i v_i\le0.99v,\qquad
 \sum_i q_i c_i(F_i+v_i^{-1/2})\le F_{\rm parent}+v^{-1/2}.
\end{equation}

\subsection{The recursion and a decreasing chain}
Fix a sufficiently large absolute integer $D\ge16$ and put $\tau=16/D$. The modified recursion uses a change of split at small states as in \cite[Proposition~3.2]{DA} and the decreasing chain of \cite[Definition~3.7 and Appendix~A]{BZ}. We keep all masses exact.

\begin{itemize}
\item At $M\le1000$, discard any anchor and use a short leaf.
\item At $M>1000$ and $v\ge\tau$, use the regular row of the incoming type if $M>U$. For $M\le U$ discard any anchor and use Silver. Pass the states in \eqref{eq:regular}.
\item At $M>1000$ and $v<\tau$, discard any anchor and start the chain below. Only its left subtrees return to these rules, each at state one.
\end{itemize}
Every state entering these rules is at least $\tau/4=4/D$. The regular child masses exceed one by Lemma~\ref{lem:rows}.

Start the chain at $m_D=M$. While $m_j/j\ge1$, use \eqref{eq:energyexact} with
\begin{equation}\label{eq:chain}
 \ell_j=\frac1j,\qquad \chi_j=\frac{j-1}{j+1},\qquad
 m_{j+1}=\chi_jm_j,\qquad
 m_j=\frac{M D(D-1)}{j(j-1)}.
\end{equation}
Run the ordinary left subtree of mass $m_j/j$ at state one and continue on the right. The right mass is at least one since $m_j\ge j$ and $j\ge D$. At the first failing index $k$, $m_k<k$ and $m_k=O_D(M^{1/3})$. Indeed if $k>D$ then $(k-1)^2(k-2)\le M D(D-1)$, and for $k=D$ we have $m_k<D$. See Figure~\ref{fig:chain}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
  mass/.style={minimum width=1.56cm,minimum height=.77cm,draw=ink,
               line width=.6pt,rounded corners=2pt,fill=ink!4,text=ink},
  reset/.style={minimum width=2.82cm,minimum height=1cm,draw=sea,
                line width=.6pt,rounded corners=2pt,fill=sea!5,text=sea,align=center},
  carry/.style={-{Stealth[length=5pt]},ink,line width=.75pt},
  new/.style={-{Stealth[length=5pt]},sea,line width=.75pt}]
\node[mass] (start) at (0,0) {$m_D=M$};
\node[mass] (next) at (4,0) {$m_{D+1}$};
\node[mass] (late) at (8,0) {$m_{k-1}$};
\node[mass] (end) at (12,0) {$m_k$};
\draw[carry] (start)--node[above] {$1$}(next);
\draw[carry,densely dashed] (next)--node[above] {$\cdots$}(late);
\draw[carry] (late)--node[above] {$1$}(end);
\node[reset] (r1) at (0,-2.02) {Mass $m_D/D$\\state $1$};
\node[reset] (r2) at (4,-2.02) {Mass $m_{D+1}/(D+1)$\\state $1$};
\node[reset] (r3) at (8,-2.02) {Mass $m_{k-1}/(k-1)$\\state $1$};
\node[reset,fill=copper!4,draw=copper,text=copper] (r4) at (12,-2.02) {$m_k<k$\\terminal fill};
\draw[new] (start)--node[right] {$D^{-2}$}(r1);
\draw[new] (next)--node[right] {$(D+1)^{-2}$}(r2);
\draw[new] (late)--node[right] {$(k-1)^{-2}$}(r3);
\draw[carry,copper] (end)--node[right] {$1$}(r4);
\end{tikzpicture}
\caption{The decreasing chain in \eqref{eq:chain}, shown for several splits. Arrow labels give the multiplier of the child's normalized cost $Q_*$ in \eqref{eq:energyexact}. Right multipliers equal one. The connector costs and the reset multipliers both have summable order $j^{-2}$. The final deterministic fill preserves the prescribed mass.}\label{fig:chain}
\end{figure}

Fill the terminal mass deterministically. While its current mass $m\ge1+\sqrt2$, use \eqref{eq:energyexact} with $\ell=1/m$, so the left child is a single observation without updates. The right mass $m(m-1)/(m+1)$ stays at least one and decreases by at least one at each split. Finish with a short leaf. This takes $O(m_k)$ observations and has $Q_*=O(1)$ since its connectors are at most two and the sum of inverse squares of successive right masses is bounded. Every chain terminates, and all its reset subtrees have mass at most $M/D$. This also proves finiteness of the entire recursion.

\subsection{Noise, observations and decisions}
We first show $\E Q_*\le K v$ at each call to the rules, for an absolute $K$ chosen after $D$. All local estimates are uniform in any preceding steps of a discarded incoming anchor with the required span. Thus induction is valid even when that anchor starts outside the subtree. Short leaves have bounded $Q_*$ since $M\le1000$. At regular nodes the slack $0.01Kv$ in \eqref{eq:regular} covers the bounded cost in \eqref{eq:coarse}. On a chain the connector $s_j=1+\ell_j\chi_jm_j$ satisfies
\[
 s_j/(\chi_jm_j)=1/j+1/(\chi_jm_j)\le 3/j .
\]
Iteration of \eqref{eq:energyexact} and the reset induction give
\[
 \E Q_*\le C+(K+9)\sum_{j\ge D}j^{-2}
             \le C+(K+9)/(D-1).
\]
This includes the terminal fill and any initial anchor cost. Since $v\ge4/D$ it is at most $Kv$ for sufficiently large $K$. At the ordinary root \eqref{eq:Z} proves the noise estimate in Proposition~\ref{prop:block}.

For expected observations use a common inductive constant times
\begin{equation}\label{eq:work}
 \work(M)
 \begin{cases}
 F_{\rm parent}+v^{-1/2}, & M>U,\\
 0.99(1+v^{-1/2}), & M\le U .
 \end{cases}
\end{equation}
At regular nodes above $U$ we have $\work(sM)/\work(M)\le s^\nu$ for $s\le1$. A child crossing below $U$ only lowers its multiplier in \eqref{eq:work}, since all fees exceed $0.99$. At or below $U$ the ratio is $s^\rho$ and the common factor $0.99$ is preserved. Equation~\eqref{eq:regular} therefore controls the child sum in both cases. Observation counts add, and short leaves fit by enlarging the common constant.

For a chain the reset allowances, before that constant, sum to at most
\begin{equation}\label{eq:resets}
 2\work(M)\sum_{j\ge D}
       \left(\frac{D(D-1)}{j^2(j-1)}\right)^\nu
       \lesssim \work(M)D^{1-\nu}.
\end{equation}
Here the fraction is at most $D^2/j^3$. Since $v^{-1/2}>\sqrt D/4$ and $1-\nu<1/2$, choose $D$ large enough that \eqref{eq:resets} consumes at most half the allowance. For $D=2^{20}$ the integral test bounds the factor in \eqref{eq:resets} by $2D^{2\nu}(D^{-3\nu}+D^{1-3\nu}/(3\nu-1))<30<0.99\sqrt D/8$. The remaining half covers the $O_D(M^{1/3})$ terminal observations after increasing the inductive constant. This proves the work estimate.

To count decisions suppose the root mass exceeds $U$. Stop the counting tree when mass first reaches $U$ or below, retaining \emph{all} children of every active regular split, even those below $U$. Treat a chain as one vertex keeping only its reset children of mass $>U$. A chain with no such child becomes a leaf. Every surviving leaf has mass at least $U/500$ by Lemma~\ref{lem:rows} or the chain rule. Use $M^\nu(F_{\rm parent}+v^{-1/2})$ throughout this counting tree, including the incoming fee at stopped nodes. By \eqref{eq:regular} and \eqref{eq:resets}, the expected sum of leaf allowances is at most the root allowance. Hence the expected leaf count is $O((M/U)^\nu)$. Every random decision occurs at a retained vertex with at least three children. In any finite rooted tree their number is bounded by the number of leaves, even in the presence of unary vertices. For a root of mass at most $U$ all descendants use deterministic rules. This concludes the proof of Proposition~\ref{prop:block}.

\section{From exact masses to a fixed budget}\label{sec:join}
We next adapt the translated-objective joins of Bai and Zhou \cite[Definitions~3.2--3.3 and Theorem~3.4]{BZ}. The observation count of a block can be random. Its mass, and hence the coefficient of its endpoint value in the join, is deterministic.

\subsection{An endpoint inequality from actual updates}
Center at a minimizer and subtract the minimum value. Smoothness then gives $f(z)\le\norm z^2/2$. During the induction allow every convex $1$-smooth function satisfying this upper envelope, even if it has no minimizer. At a point $x$ with $g=\nabla f(x)$, $G=\norm g^2$, $y=x-g$ and $\phi=f(x)-G/2$, put
\[
 Q^*(x)=\ip g x-f(x)-G/2,\qquad
 A_M(x)=\norm x^2+2(M-1)f(x)+M(M-1)G.
\]
We have $Q^*(x)\ge0$ since $f(x)+\ip g{g-x}\le f(g)\le G/2$. For a fresh mass-$M$ block of Proposition~\ref{prop:block} from $X$ to $x$,
\begin{equation}\label{eq:endpoint}
 \E A_M(x)\le \E\norm X^2+K\sigma^2 M^2 .
\end{equation}
Indeed, for each \emph{actual} internal update, conditional on the tree and the history before the call,
\[
 \norm{x_i}^2-\E_i\norm{x_{i+1}}^2
 =h_i[2 f_i+(1-h_i)G_i+2Q^*(x_i)]-h_i^2\E_i\norm{\xi_i}^2 .
\]
Sum over the internal steps using $\sum h_i=M-1$, substitute \eqref{eq:mass} and average over trees to get
\begin{equation}\label{eq:actual}
 \E\left[A_M(x)+\calC+2\sum_{\rm internal}h_iQ^*(x_i)\right]
 =\E\norm X^2+\E\sum_{\rm internal}h_i^2\norm{\xi_i}^2 .
\end{equation}
Since $h_i\ge0$, the sum involving $Q^*$ is nonnegative. Drop it, use $\sum h_i^2\le(M-1)^2$ and apply \eqref{eq:block}. This proves \eqref{eq:endpoint}, including the empty block $M=1$. The virtual step in \eqref{eq:tel} would yield $\norm y^2+2M\phi+M^2G=A_M(x)-2Q^*(x)$. Its final term has the wrong sign to drop here.

\subsection{Prepending steps and blocks}
Suppose a fresh suffix started at $z$ gives
\begin{equation}\label{eq:suffix}
 2\E f(x_{\End})\le\norm z^2/D+v\sigma^2
\end{equation}
for the enlarged class and any admissible response rule. The parameters $D,v$ in this section are independent of the state construction in Section~\ref{sec:cost}. An empty suffix has $D=1$, $v=0$.

Prepend a step $s$ at $x$. For $0\le\lambda\le1$ the translated function
\[
 \widetilde f(z)=f(z+\lambda y)-\lambda\phi
\]
is in the same class. Indeed convexity gives $f(z+\lambda y)\le(1-\lambda)f(z)+\lambda f(z+y)$, and smoothness at $x$ gives $f(z+y)\le\norm z^2/2+\phi$. With the past fixed, apply \eqref{eq:suffix} after the step to this translated objective. Its gradients agree at corresponding points, so the original kernel, with coordinates translated and time indices shifted by the realized prefix length, is admissible. The suffix choices are fresh. Conditional on the history before this step, the bound for twice the expected final value becomes
\begin{equation}\label{eq:translation}
 A+\left(v+\frac{s^2}{D}\right)\sigma^2,\qquad
 A=2\lambda\phi+\frac{\norm{(1-\lambda)x-(s-\lambda)g}^2}{D}.
\end{equation}
Indeed the translated start is $(1-\lambda)x-(s-\lambda)g-s\xi$, and the cross term vanishes by \eqref{eq:oracle}. This is the argument of \cite[(3.21)--(3.22)]{BZ} with independent random suffixes.

\paragraph{A single short step.}
For $0<s\le1$ put $D'=D+2s$ and $\lambda=s/(D'-1)\in[0,1/2]$. Completing the square gives
\[
 \norm x^2-D'A
 =2D'\lambda Q^*(x)+\frac{s[2(D'-1)-D's]}{D(D'-1)^2}\norm{x-D'g}^2\ge0,
\]
since $D\ge1$ and $2(D'-1)-D's\ge s(3-2s)$. The new noise parameter is $v'=v+s^2/D$.

\paragraph{A block and its connector.}
Prepend a mass-$M$ block with endpoint $x$, followed by the step $s=1+t$, where $t>0$ solves $t(D+2t)=MD$. Set
\[
 D'=D+2(M+t),\qquad \lambda=2M/D'.
\]
Then $1-\lambda=\sqrt{D/D'}$ and $s-\lambda=(M+1)(1-\lambda)$. Thus
\[
 D'A=4M\phi+\norm{x-(M+1)g}^2=A_M(x)-2(M+1)Q^*(x).
\]
Apply \eqref{eq:endpoint} and average over the block to obtain \eqref{eq:suffix} with
\begin{equation}\label{eq:increment}
 v'=v+s^2/D+K M^2/D'.
\end{equation}
All coefficients are fixed before that block runs. In particular the proof never conditions the signed inequality \eqref{eq:endpoint} on a shorter realized length.

\subsection{A graded list of blocks}
Let $T\ge U\ge1$ and let $b\ge1$ be an integer. Following the taper and graded masses of \cite[(3.37)--(3.38) and (3.47)]{BZ}, first build a terminal suffix by prepending $s=r/b$ successively for $r=1,\ldots,b$. Before addition $r$ we have $D=1+r(r-1)/b$, so $s^2/D\le2/b$. This leaves $D=b+2$ and $v\le2$.

Next prepend $b$ independent blocks with their connectors, in order $r=1,\ldots,b$ of addition, with $M_r=1+Tr/b$. Before addition $r$ we have $D\ge b+Tr(r-1)/b$. For $r\ge2$, use $s\le1+M_r$, $D'\ge D$ and
\[
 \frac{(1+M_r)^2}{D}
 \lesssim \frac1b+\frac{T^2r^2/b^2}{Tr(r-1)/b}
 \lesssim\frac{1+T}{b}.
\]
For $r=1$ use $t^2\le M_1D/2$ and $D'\ge2M_1$ in \eqref{eq:increment} to bound the increase by $O(1+T/b)$. In total $v\lesssim T$ and $D\ge bT$. Returning to the original centered instance and using $M_r\le2T$ yields
\begin{equation}\label{eq:graded}
 \begin{aligned}
 \E[f(x_{\End})-f_\star]&\lesssim (bT)^{-1}+\sigma^2 T,\\
 \E[\text{steps}]&\lesssim b\work(T),\qquad
 \E[\text{binary decisions}]\lesssim b(T/U)^\nu.
 \end{aligned}
\end{equation}
The extra connector per block is included in its observation count and the taper adds $b$ steps. These are bounds before restriction of the law, at the last iterate of the random-length list. With $U=1+T$ instead, the same argument gives zero decisions and $O(b T^\rho)$ steps since all $M_r\le U$.

\subsection{Choosing the two scales}
First use a nominal step budget $m\ge1$ with $\sigma\le m^{-1/2}$. The deterministic version takes
\[
 T=\min\{m^{1/\rho},(m\sigma^2)^{-1/(2-\rho)}\},\qquad
 b=\lceil m/T^\rho\rceil,
\]
interpreting the second entry as infinity when $\sigma=0$. Here $T\ge1$ and $bT^\rho\le2m$. The gap in \eqref{eq:graded} is $O(d_\rho(m))$ by balancing $T^{\rho-1}/m$ against $\sigma^2T$ or taking $T=m^{1/\rho}$.

For nominal budgets $m\ge B'\ge1$, put
\begin{equation}\label{eq:choice}
 U=(m/B')^p,\qquad N'=m/U^{\rho-\nu}=B'U^\nu,\qquad
 T=\min\{(N')^{1/\nu},(N'\sigma^2)^{-1/(2-\nu)}\}.
\end{equation}
If $T\ge U$, choose $b=\lceil N'/T^\nu\rceil$. Then $b\work(T)\le2m$ and $b(T/U)^\nu\le2B'$. As before, $T^{\nu-1}/N'+\sigma^2T\lesssim d_\nu(N')$. If $T<U$, then $(N')^{1/\nu}\ge U$ implies $m\sigma^2 U^{2-\rho}>1$. At equality the two noise terms of $d_\nu(N')$ and $d_\rho(m)$ both equal $\sigma^2U$, and the former grows faster with $\sigma$. Also $(N')^{-1/\nu}\le m^{-1/\rho}$. At equality $U\le m^{1/\rho}$ gives $\sigma^2U=U^{\rho-1}/m\ge m^{-1/\rho}$. Consequently $d_\nu(N')\ge d_\rho(m)$ when $T<U$, and the deterministic construction suffices. In all cases take the better available bound.

\subsection{One restriction and a fair seed}\label{sec:restrict}
Choose a large absolute $C_0$ and set $m=n/C_0$, $B'=B/C_0$ when $n\ge B\ge C_0$. This leaves $U$ in \eqref{eq:choice} unchanged and replaces $N$ in Theorem~\ref{thm:finite} by $N/C_0$, changing risk bounds by at most absolute factors. By \eqref{eq:graded} we can make the expected numbers of steps and binary choices at most $n/4$ and $B/4$. In the schedule draw retain the entire forest exactly when both costs are at most $n$ and $B$, respectively. By Markov's inequality the probability of retention is at least $1/2$. Append zero steps to reach length $n$.

To justify restriction, fix the instance and an oracle designed for the retained law. Use its kernels under the unrestricted draw, keeping its inference rule fixed. Give exact answers beyond $n$ and on unused histories needing an extension. If the moment conditions hold only almost surely, replace violating kernels by exact answers on the exceptional histories. Testing the kernel moments makes this modification measurable and leaves the retained experiment unchanged.

Let $E$ be the retention event and $\mathcal L$ the terminal loss on the unrestricted forest under these kernels. The oracle receives no advance notice of the realized length. On $E$, using the same innovations gives exactly the retained trajectory up to padding, which preserves its endpoint. Hence the retained mean is $\E[\mathcal L\mathbf 1_E]/\PP(E)\le2\E\mathcal L$. This step uses nonnegative loss on the original instance, after all signed corrections have been averaged. It extends the length restriction of \cite[Appendix~E]{D} to both caps and causal replay.

In a fixed parsing order the completed strings of binary decisions are prefix-free, as the rule determines when to stop without reading the next symbol. Hence the retained law has at most $K\le 2^B$ different lists. The split probabilities need not be dyadic. Write $\pi_i$ for the retained probabilities, $N_s=2^B$, and assign the $N_s$ equally likely seeds to lists with integer counts bounded by $\lfloor2N_s\pi_i\rfloor$. This is possible since the caps sum to at least $2N_s-K\ge N_s$. The resulting law is pointwise bounded by twice the retained law, so replay and nonnegativity cost at most one further factor two. This proves existence of a fixed-length seed map. We do not bound its storage, sampling time or arithmetic precision.

For $1\le B<C_0$ use the deterministic construction. Indeed $N=n^{\nu/\rho}B^{1-\nu/\rho}$ and $d_\nu(n^{\nu/\rho})\ge d_\rho(n)$ in our range, by the scale comparison above or direct substitution at $\sigma=n^{-p}$ and monotonicity of the ratio of noise terms. Bounded changes in $B$ cost only a constant factor. The deterministic construction with $m=n/C_0$ fits $n$ steps, and bounded $n$ can use the zero list since $d\ge n^{-p}$. This proves \eqref{eq:upper} and Theorem~\ref{thm:finite}.

\subsection{Reading the threshold}
\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
A fair seed of length $B$ gives log support at most $B$ and hence $H\le B$. For $B\ge1$ the converse follows from \eqref{eq:lower} since $L\le2B$. Rounding a fractional cap down for the construction costs only a constant factor. For $0\le B<1$ use $L\le2$ in \eqref{eq:lower} together with the deterministic upper bound.

If $\sigma\ge n^{-p}$ then $N^{-1/\nu}\le n^{-p}\le\sigma$, so the noise term dominates in $d_\nu(N)$. By \eqref{eq:scale}, $n=d^{-\rho}B_0^{1-\rho}$, whence $U=(n/B_0)^p=(dB_0)^{-p\rho}=1/(dB_0)$ at $B=B_0$.
Thus $d_\nu(N)=d$ there, as $\sigma^2U=d$. Its dependence on $B$ is $B^{-(1-\nu/\rho)/(2-\nu)}=B^{-\gamma}$, proving \eqref{eq:threshold}. If $\sigma\le n^{-p}$, $d=n^{-p}$, and monotonicity in $\sigma$ bounds $d_\nu(N)$ above by its value $n^{-p}B^{-\gamma}$ at the boundary. In both regimes $B/B_0\to\infty$ implies $R_B/d\to0$. On any subsequence where $B/B_0$ stays bounded, the lower bounds keep $R_B/d$ bounded away from zero, since $B_0=1$ in the low-noise regime.
\end{proof}

\section{Concentration and other entropy budgets}\label{sec:entropy}
The thresholds for support and Shannon entropy concern a large portion of the distribution. They allow the probabilities of a small number of lists to behave quite differently.

\begin{corollary}\label{cor:mass}
Suppose $n^{-p}\le\sigma\le n^{-1/2}$. Every set of $k\ge1$ lists with probability $q$ satisfies
\begin{equation}\label{eq:concentration}
 q\lesssim \frac{R(\mu)}{d}\max\left\{1,\sqrt{(1+\log_2 k)/B_0}\right\}.
\end{equation}
In particular if $R(\mu)=o(d)$, even the heaviest $\exp(O(B_0))$ atoms have vanishing total probability.
\end{corollary}
\begin{proof}
For $q>0$ condition the law on the set. Any admissible kernel for that restricted law extends as in Section~\ref{sec:restrict}, so its risk is at most $R(\mu)/q$. The conditional entropy is at most $\log_2 k$. Apply \eqref{eq:lower} and use $B_0=(\sigma/d)^2$.
\end{proof}

For countable laws define $H_r=(1-r)^{-1}\log_2\sum_i\pi_i^r$ for $0<r\ne1$ and $H_\infty=-\log_2\max_i\pi_i$. When $0<r<1$, Jensen's inequality gives $H\le H_r$, and $H_r$ is at most the log support size by concavity. Hence Theorem~\ref{thm:threshold} also holds for a cap on $H_r$ in this range.

\begin{corollary}\label{cor:renyi}
For $n^{-p}\le\sigma\le n^{-1/2}$, let $R_*$ denote the infimum over all countable laws, with the sign convention fixed. For each fixed $1<r\le\infty$ and $h\ge0$,
\begin{equation}\label{eq:renyi}
 \inf_{\mu:\ H_r(\mu)\le h}R(\mu)
 \asymp_r\max\{R_*,d\,2^{-(1-1/r)h}\},
\end{equation}
where the infimum is over countable laws and $1/\infty=0$.
\end{corollary}
\begin{proof}
Order the probabilities decreasingly. Apply \eqref{eq:concentration} to the first $k$ to get
\[
 \pi_{(k)}\lesssim \frac{R(\mu)}d\,\frac{\sqrt{1+\log_2 k}}k.
\]
The sequence on the right after removing the scale factor belongs to $\ell_r$ for each $r>1$, including $\ell_\infty$. Thus $\norm{\pi}_r\lesssim_r R(\mu)/d$, whereas the cap forces $\norm{\pi}_r\ge t=2^{-(1-1/r)h}$. For the reverse bound mix an arbitrarily near-optimal countable law with a deterministic $O(d)$ list of weight $t$. An atom of mass at least $t$ ensures the cap. A fixed kernel facing the mixture induces a valid kernel on each component by replay. Therefore the risk is at most the weighted sum of the component risks.
\end{proof}

For $\sigma=n^{-\alpha}$ with fixed $1/2<\alpha<p$, Theorem~\ref{thm:finite} with $B=n$ gives $R_*/d\lesssim n^{-\gamma(1-\beta)}$. Accordingly every fixed positive multiple of $\log n$ as a cap on $H_r$, $r>1$, allows some polynomial gain, whereas $o(\log n)$ does not. The mixture can still require many fair bits. Neither \eqref{eq:renyi} nor the threshold theorem determines $R_*$ or the optimal risk at a given budget above threshold. The cancellation argument depends on the absence of a separate signal of future steps, and gives no guarantee in a model disclosing the entire list to the oracle.

\section*{Contributions}
Mark Gladden directed the research and takes responsibility for the manuscript. AI tools contributed to the mathematical derivations, criticism of the arguments, literature review, computations and preparation of the text and figures. The results are justified by written proofs.

\small
\setlength{\bibsep}{5pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{13}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Altschuler and Parrilo(2023)]{silver}
Jason~M. Altschuler and Pablo~A. Parrilo.
\newblock Acceleration by stepsize hedging {II}: {Silver} stepsize schedule for
  smooth convex optimization, 2023.
\newblock \href{https://arxiv.org/abs/2309.16530v1}{arXiv:2309.16530v1}.

\bibitem[Arjevani and Shamir(2016)]{AS}
Yossi Arjevani and Ohad Shamir.
\newblock On the iteration complexity of oblivious first-order optimization
  algorithms, 2016.
\newblock \href{https://arxiv.org/abs/1605.03529v1}{arXiv:1605.03529v1}.

\bibitem[Bai and Zhou(2026)]{BZ}
Luwei Bai and Baoyu Zhou.
\newblock A near optimal stepsize schedule for stochastic gradient method in
  smooth convex optimization, 2026.
\newblock \href{https://arxiv.org/abs/2612.38556v1}{arXiv:2612.38556v1}.

\bibitem[D'Ambrosio(2026)]{DA}
Ian D'Ambrosio.
\newblock Predetermined-step stochastic gradient descent has exact last-iterate
  exponent {$\min\{p,(p+(2p-2)\alpha)/(2p-1),\alpha+1/2\}$}, 2026.
\newblock \href{https://hexagonmath.org/pdf/2612.05073v1}{Hexagon
  2612.05073v1}.

\bibitem[Divilkovskiy(2026)]{D}
Maxim Divilkovskiy.
\newblock Adaptive gradient descent breaks the {Silver} rate, 2026.
\newblock \href{https://arxiv.org/abs/2612.38130v1}{arXiv:2612.38130v1}.

\bibitem[Heinrich(2020)]{Heinrich}
Stefan Heinrich.
\newblock Lower bounds for the number of random bits in {Monte Carlo}
  algorithms, 2020.
\newblock \href{https://arxiv.org/abs/2012.12774v1}{arXiv:2012.12774v1}.

\bibitem[Hu and Ouyang(2026)]{HO}
Hao Hu and Yuyuan Ouyang.
\newblock Stochastic interpolation via a polynomial-size semidefinite program,
  2026.
\newblock \href{https://arxiv.org/abs/2612.00831v1}{arXiv:2612.00831v1}.

\bibitem[Jeong and Hong(2026)]{JH}
Yechan Jeong and Youngjoon Hong.
\newblock {Silver} rate is sharp for gradient descent, 2026.
\newblock \href{https://arxiv.org/abs/2611.30100v2}{arXiv:2611.30100v2}.

\bibitem[Li(2026{\natexlab{a}})]{geometry}
Xiaoyu Li.
\newblock The geometry of step sizes at the {Silver} rate: {R\'enyi} entropy,
  {Hausdorff} limits, and arithmetic tensor costs, 2026{\natexlab{a}}.
\newblock \href{https://hexagonmath.org/pdf/2612.04030v1}{Hexagon
  2612.04030v1}.

\bibitem[Li(2026{\natexlab{b}})]{order}
Xiaoyu Li.
\newblock The information cost of order in gradient descent,
  2026{\natexlab{b}}.
\newblock \href{https://hexagonmath.org/pdf/2612.04787v1}{Hexagon
  2612.04787v1}.

\bibitem[Mamalis et~al.(2022)Mamalis, Stipanovi\'{c}, and Voulgaris]{mamalis}
Theodoros Mamalis, Du\v{s}an Stipanovi\'{c}, and Petros Voulgaris.
\newblock Stochastic learning rate optimization in the stochastic approximation
  and online learning settings, 2022.
\newblock \href{https://arxiv.org/abs/2110.10710v2}{arXiv:2110.10710v2}.

\bibitem[Shen and Li(2026)]{SL}
Jiarun Shen and Xiao Li.
\newblock Minimax limits of adaptive averaging and batching in {SGD}, 2026.
\newblock \href{https://arxiv.org/abs/2612.34814v1}{arXiv:2612.34814v1}.

\bibitem[Tsai et~al.(2026)Tsai, Fatkhullin, Zhang, and He]{Tsai}
Chung-En Tsai, Ilyas Fatkhullin, Liang Zhang, and Niao He.
\newblock Lower bounds for anytime acceleration of gradient descent, 2026.
\newblock \href{https://arxiv.org/abs/2607.02053v1}{arXiv:2607.02053v1}.

\end{thebibliography}
\end{document}